\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[letterpaper,hmargin=1.02in,top=.98in,bottom=.94in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Energy-limited circuits and digit transport on oscillator chains},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N_0}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\ii}{\mathbf 1}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\title{Energy-limited circuits and digit transport on oscillator chains}
\begin{document}
\makeatletter
\begin{center}
{\LARGE\@title\par}\vspace{.65em}
{\large Mark Gladden - Astra 6.2\par}\vspace{.1em}
{\small EQP.ai research laboratory\par}
\end{center}
\makeatother
\begin{abstract}
An oscillator occupation number can be read as a stack of binary digits. Move each digit height by the same signed displacement at every site, with a common bound over heights. We prove that this transport is an exact finite-depth, finite-range circuit if and only if the partial sums of the displacements are bounded. Each gate and its inverse must obey an affine bound on the total occupation of its finite block, but need not preserve digits or be Gaussian. Purified harmonic Gibbs states detect every partial sum up to bounded error. Conversely, swaps of adjacent heights compile the transport in depth at most twelve times the largest absolute partial sum. The resulting quotient contains an additive copy of the reals and nontrivial classes with zero asymptotic slope. The criterion persists for every positive power of the number operator. Separate constructions absorb finite spin shifts with harmonic ancillas and translate the whole oscillator in two layers with logarithmic energy. In contrast, a Gibbs entropy bound preserves the spin index for an exponentially spaced ancillary spectrum. The classification concerns digit transports and their circuit orbits, not all oscillator automata.
\end{abstract}

\section{Which part of an oscillator can a circuit shift?}
Write an occupation number as a string of binary digits, with only finitely many ones. Consider two operations on an infinite chain of such oscillators. The first shifts the lowest digit of every site one step to the right. The second shifts the entire oscillator one step to the right. Both operations conserve the total number. Yet the first can be performed in six nearest-neighbor circuit layers whose gates increase the number by at most a factor of two. The second cannot be performed by \emph{any} fixed finite-depth local circuit if each gate and its inverse can increase mean number only affinely. Moving the bottom digit uses an infinite supply of higher digit rows inside each site. Moving the whole oscillator leaves no such reserve.

A site is a position on the chain, and a height is the digit of weight \(2^k\) within a site. Assign every height \(k\) an integer velocity \(v_k\) and transport that digit from site \(x\) to \(x+v_k\). The velocities do not depend on \(x\), and their absolute values have a common finite bound. Write \(U_v\) for the resulting locality-preserving automorphism in the convention in which a transported state moves in the indicated direction.
\begin{theorem}[Digit transport]\label{thm:main}
On the full oscillator block algebras with number as reference energy, let \(v,w\) be bounded integer velocity sequences. There is a finite-depth, finite-range circuit of two-sided energy-limited gates implementing \(U_vU_w^{-1}\) exactly if and only if
\begin{equation}\label{criterion}
 M=\sup_{j\ge0}\left|\sum_{k=0}^{j}(v_k-w_k)\right|<\infty .
\end{equation}
If finite, \(M\) gives a depth bound \(12M\). The constructed gates act on one site or two neighbors, have number multiplier at most two in both directions, and need no additive allowance or external ancilla. The necessary condition applies to all unitaries satisfying the energy bounds, not only to digit permutations. The criterion is unchanged if circuit factors are allowed on either side of the transports.
\end{theorem}

The proof has two parts. Across one spatial cut, a purified thermal probe measures signed information transfer. The number of digit heights resolved by the probe grows logarithmically with its mean occupation. This converts a bound for \emph{every} admissible circuit into a bound on the signed displacement summed up to \emph{every} digit height. For the converse, that partial sum is the number of counterpropagating row shifts needed across an edge between neighboring heights. Only its supremum enters the spatial depth.

For finite-dimensional sites, Gross, Nesme, Vogts and Werner classify one-dimensional quantum cellular automata (QCA) modulo circuits by a positive rational index \cite{gnvw}. The chiral mutual information of Duschatko, Dumitrescu and Potter \cite{ddp} and its index formula in Ranard, Walter and Witteveen \cite{rww} motivate our thermal probe. In an unrestricted infinite-dimensional block algebra even the full shift has a two-layer implementation \cite[Remark~4.18]{jst}. We use the energy-limited framework of van Luijk \cite{vl} to constrain the intermediate gates. This restriction is not a Gaussian condition on the dynamics, as in the setting of \cite{gong}, nor a modification of the local algebra to a fusion spin chain, where irrational indices also occur \cite{fusion}.

Sections~\ref{sec:setting}--\ref{sec:construction} give the probe, the circuit bound and the construction. Section~\ref{sec:classes} describes the quotient and the limits of interpreting it as a continuous index. Section~\ref{sec:spectra} examines how changing the reference energy changes transport. A finite-ring estimate for correlated outputs in Section~\ref{sec:ring} separates what follows from Gibbs comparison alone from what would be needed for a general single-cut index.

\section{Local algebras and thermal probes}\label{sec:setting}
For a finite set \(B\subset\Z\) let \(\HH_B=\bigotimes_{x\in B}\ell^2(\N)\) and take the algebra \(\mathcal{L}(\HH_B)\) of \emph{all} bounded operators. The chain algebra is the norm closure of the increasing union over spatial intervals, with inclusions given by tensoring the identity. Tensor products within finite blocks are spatial von Neumann tensor products. A strict QCA here is an automorphism locally normal in both directions which, as well as its inverse, maps each interval algebra into its enlargement by a fixed radius. This setup imposes no norm-density assumption on operators involving only finitely many digit heights.

Let \(H\ge0\) be a one-site reference Hamiltonian and put \(K_B=\sum_{x\in B}H_x\). A gate is a unitary \(G\) on \(\HH_B\). We require finite nonnegative constants, independent of occupation, such that as quadratic forms
\begin{equation}\label{forms}
 G^*K_BG\le aK_B+b\ii,\qquad GK_BG^*\le a'K_B+b'\ii .
\end{equation}
Thus \(G\) maps the form domain of \(K_B\) onto itself. These inequalities apply to arbitrary superpositions, not merely to the diagonal matrix elements in an occupation basis. A circuit is a fixed finite number of layers of spatially disjoint gates on blocks of uniformly bounded diameter. The constants in \eqref{forms} may depend on the gate. Imposing uniform constants throughout a circuit gives the same digit criterion: the constructed gates already have them, and the obstruction uses only finitely many constants at one cut. The restriction concerns intermediate gates, not only the energy of the final map. An affine state-independent bound is natural when energy is required to remain finite on \emph{every} state of finite mean energy \cite[Lemma~2.6 and Proposition~2.11]{vl}.

For harmonic energy \(H=N\), with \(N|n\rangle=n|n\rangle\), the map from a binary string to \(\sum_{k\ge0}2^k b_k\) identifies a site with the incomplete Hilbert tensor product of two-dimensional digit spaces based at zero. Equivalently its orthonormal basis consists of finite subsets of digit heights. Partitions of the wires into subsets give honest Hilbert tensor factorizations by splitting these finite subsets. On the incomplete product over all sites based at vacuum, the wire permutation defining \(U_v\) and its inverse give unitaries on the finite-excitation basis. This is a faithful representation of each block algebra. Wires of \(B\) are carried into \(B^{+r}=\{x:\operatorname{dist}(x,B)\le r\}\), \(r=\|v\|_\infty\). Splitting the wires in the enlarged block into their images and the rest shows that the action on \(\mathcal{L}(\HH_B)\) is unitary identification followed by tensoring an identity, hence normal on the \emph{whole} block. This defines the automorphism of the chain algebra, not just a rule for diagonal observables. The number carried by the preimage of a block is bounded by the number in its enlarged block in either direction. This follows on number basis vectors by counting occupied wires with their unchanged weights and then as an inequality of positive forms.

At inverse temperature \(\beta>0\) assume \(Z_\beta=\Tr e^{-\beta H}<\infty\) and \(E_\beta=\Tr(H\gamma_\beta)<\infty\), where \(\gamma_\beta=e^{-\beta H}/Z_\beta\). Its entropy is \(s_\beta=\beta E_\beta+\log Z_\beta\). Choose an eigenbasis of \(H\) and purify \(\gamma_\beta\) at each site with a stationary reference copy. In the spin and digit examples below we use the product basis indicated by those factorizations. This specifies a product state on the doubled chain without requiring an infinite vector in the vacuum representation. The system evolves and the references remain in place. Write \(L=\{x\le0\}\), \(R=\{x\ge1\}\), and use unprimed letters for outputs and primed letters for the references. Define
\begin{equation}\label{chi}
 \chi_\beta(U)=\tfrac12\big[I(L':R)-I(R':L)\big].
\end{equation}
We use natural logarithms and \(I(A:B)=D(\rho_{AB}\Vert\rho_A\otimes\rho_B)\). A half-chain mutual information is the supremum of its finite-interval restrictions on the two sides. Monotonicity gives an increasing limit. For the circuits and digit transports used below both terms are finite at positive temperature. We prove this directly in each case. Thus \eqref{chi} never requires subtracting two infinite half-chain entropies.

For the oscillator put \(E=(e^\beta-1)^{-1}\). Its occupation probabilities and entropy are
\begin{equation}\label{harmonic}
 p_n=(1-e^{-\beta})e^{-\beta n},\qquad
 s(E)=(E+1)\log(E+1)-E\log E=\log E+1+o(1).
\end{equation}
Here \(s(E)=s_\beta\), and we also write \(\chi_E\) when this probe is specified by its mean. The purification is \(\sum_n\sqrt{p_n}\,|n\rangle'|n\rangle\).

\section{Entropy capacity at one cut}\label{sec:capacity}
\begin{lemma}[Reduction to a finite block]\label{lem:collar}
Let \(C\) be an admissible circuit. There are circuits acting separately on its output halves and a unitary \(V\) on a finite interval around the cut such that
\[
 C=(C_L\otimes C_R)V .
\]
The collar gate \(V\) satisfies \eqref{forms} for the sum of the reference energies on that interval. Moreover \(\chi_\beta(C)=\chi_\beta(V)\).
\end{lemma}
\begin{proof}
In layer \(i\) write \(D_i=A_iF_i\), splitting off the product \(F_i\) of the finitely many cut-crossing gates. All gates in the layer commute. Let \(A^{(i)}=A_i\cdots A_1\), and \(D^{(i)}=D_i\cdots D_1\). Then
\[
 (A^{(i)})^{-1}D^{(i)}=
 (A^{(i-1)})^{-1}F_i A^{(i-1)}
 (A^{(i-1)})^{-1}D^{(i-1)}.
\]
Conjugation in the first factor needs only the gates of the preceding layers in the finite backwards causal neighborhood of \(F_i\). Iteration realizes \(V\) as a finite product of gates and inverse gates in a single interval. Enlarging a gate region preserves the bounds after increasing \(a,a'\) to at least one. Composing the affine inequalities proves the assertion about \(V\). The product of the \(A_i\) is the disjoint action on the output halves. It does not change their cross-reference mutual informations: each finite output window is mapped into a finite window in the same half, and applying data processing and then the inverse gives equality of the suprema. Outside the collar, \(V\) leaves all purifications as independent pairs on the same side of the cut.
\end{proof}

\begin{theorem}[Circuit information bound]\label{thm:gibbs}
For the Gibbs probe of \(H\) described in Section~\ref{sec:setting}, a fixed admissible circuit and a fixed cut have constants \(a,b\) and a finite collar size \(m\), independent of \(\beta\), such that
\begin{equation}\label{capacity}
 |\chi_\beta(C)|\le \beta(a m E_\beta+b).
\end{equation}
In particular harmonic number bounds imply \(\chi_E(C)=O_C(1)\) as \(E\to\infty\). If \(\beta E_\beta\to0\) as \(\beta\downarrow0\), then \(\chi_\beta(C)\to0\).
\end{theorem}
\begin{proof}
Let \(m=m_L+m_R\) count collar sites, write \(K=K_L+K_R\) for their energy, and set \(\rho=V\gamma_\beta^{\otimes m}V^*\) and \(Q=\Tr\rho K\). Then \(Q\le am E_\beta+b\). For \(j=L,R\), relative entropy with respect to the product Gibbs state gives
\begin{equation}\label{gibbsvar}
 S(\rho_j)\le m_j\log Z_\beta+\beta\Tr(\rho_j K_j).
\end{equation}
The Gibbs variational bound applies to any state of finite energy at such a \(\beta\), so these entropies are finite. The same holds for the mixed reference/output subsystems by subadditivity; the references already have finite entropy. In the pure state on all four collar subsystems the mixed marginals \(L'R\) and \(R'L\) are complementary. Their entropies cancel in \eqref{chi}, leaving
\begin{equation}\label{balance}
 2\chi_\beta(V)=(m_L-m_R)s_\beta+S(\rho_R)-S(\rho_L)
                =\delta_R-\delta_L ,
\end{equation}
where \(\delta_j=S(\rho_j)-m_j s_\beta\). Since \(S(\rho)=ms_\beta\), their sum is \(I(L:R)_\rho\ge0\). Each \(\delta_j\) is at most \(\beta(\Tr\rho_j K_j-m_jE_\beta)\le\beta Q\) by \eqref{gibbsvar}. Half the absolute difference of two numbers of nonnegative sum is at most their maximum. Lemma~\ref{lem:collar} now gives \eqref{capacity}, including the case of an empty side with zero entropy. Finally \(\beta E_\beta=\beta/(e^\beta-1)\le1\) in the harmonic case.
\end{proof}

This estimate excludes the full harmonic right shift since exactly one whole purification crosses to the right and none to the left, giving \(\chi_E=s(E)\). It also gives a way to locate the cost of circumventing the obstruction without attributing the cost to the wrong gate. For any fixed cut unitary on \(m_L,m_R>0\) harmonic modes with finite marginal energies at each \(E\), suppose \(\chi_E=\alpha s(E)+O(1)\) with \(\alpha>0\). The identity \(\delta_R-\delta_L=2\chi_E\) and \(\delta_R+\delta_L\ge0\) imply
\[
 S(\rho_R)\ge (m_R+\alpha)s(E)-O(1).
\]
If \(Q_R=\Tr\rho_R K_R\), apply \eqref{gibbsvar} at the temperature with mean \(Q_R/m_R\). For \(Q_R=0\) the marginal is vacuum; the entropy lower bound rules this out for large \(E\). Otherwise this gives \(S(\rho_R)\le m_Rs(Q_R/m_R)\le m_R[1+\log(1+Q_R/m_R)]\), using \(\log(1+1/u)\le1/u\). Thus \(Q_R\ge c E^{1+\alpha/m_R}\) for large \(E\) and a constant \(c>0\). For negative \(\alpha\) the roles exchange. This is a lower bound for a \emph{reduced collar unitary}. It is not such a bound on an individual forward gate before taking the inverses in Lemma~\ref{lem:collar}.

\begin{example}[Why a fixed temperature is insufficient]\label{ex:fixed}
Swap \(|0,1\rangle\) with \(|1,1\rangle\) on the two sites straddling the cut and fix every other basis state. In either direction the total number increases by at most one. At \(E=1\) the right marginal is unchanged, while the first two left probabilities change from \((1/2,1/4)\) to \((7/16,5/16)\). Indeed the occupation probabilities are \(p_n=2^{-n-1}\) and the exchanged joint probabilities are \(1/8\) and \(1/16\). With \(h(p)=-p\log p\), \eqref{balance} gives
\[
 \chi_{E=1}=\tfrac12\,[h(1/2)+h(1/4)-h(7/16)-h(5/16)]
        \simeq-0.01600466 .
\]
All higher terms cancel exactly. A circuit can have nonzero directed information on a genuine thermal input.
\end{example}

\section{Reading the sums and constructing the circuit}\label{sec:construction}
Let \(B_{-1}(v)=0\) and \(B_j(v)=\sum_{k=0}^j v_k\). We first prove \eqref{criterion} is necessary. The factorization
\[
 \prod_{k=0}^{K-1}(1+q^{2^k})=\frac{1-q^{2^K}}{1-q},\qquad q=e^{-\beta},
\]
shows on passage to the limit that the harmonic Gibbs digits are independent Bernoulli variables, with success probabilities \((1+e^{\beta 2^k})^{-1}\). Their sum of success probabilities is finite, so this is supported on the finite-subset basis. Their canonical purification is correspondingly a product of digit-pair purifications. Define the entropy of one such digit at parameter \(y\) by
\begin{equation}\label{f}
 f(y)=\log(1+e^{-y})+\frac{y}{1+e^y}.
\end{equation}
At height \(k\), a right-moving row of speed \(v_k>0\) sends exactly \(v_k\) pairs across the cut in the positive direction. At \(v_k<0\), the \(-v_k\) crossing pairs go left. Each crossing pair contributes twice its digit entropy to the corresponding mutual information. All other wires contribute zero. The relevant sites lie within distance \(r\) of the cut. Within these finitely many sites, entropies of subsets of independent digits are sums of their entropies (equivalently, sum the log probabilities of their finite configurations). They are finite since \(\sum_k f(\beta2^k)=s(E)<\infty\). This yields the exact formula
\begin{equation}\label{thermalflow}
 \chi_\beta(U_v)=\sum_{k\ge0} v_k f(\beta2^k).
\end{equation}
In particular the diagnostic is additive for compositions in this family by the wire identity \(U_v U_w=U_{v+w}\).

\begin{lemma}[Uniform resolution in height]\label{lem:step}
For \(t=\log_2(1/\beta)\ge1\) there is an absolute \(c<\infty\) with
\begin{equation}\label{step}
 \left|\chi_\beta(U_v)-(\log2)\sum_{0\le k<t}v_k\right|\le c\|v\|_\infty .
\end{equation}
Hence \(\chi_\beta(U_v)\) is bounded at high temperature exactly when \(B_j(v)\) is bounded in \(j\).
\end{lemma}
\begin{proof}
Differentiating \eqref{f} gives \(f'(y)=-y e^y/(1+e^y)^2\), so \(0\le\log2-f(y)\le y^2/8\) for \(0\le y\le1\). For \(y\ge1\), \(0\le f(y)\le(1+y)e^{-y}\). In the sum with \(y=2^{k-t}\), the first errors are bounded by a geometric series. For \(k=\lceil t\rceil+\ell\) the latter are bounded by \((1+2^\ell)e^{-2^\ell}\), using monotonicity of \((1+y)e^{-y}\). Thus the sum of absolute errors against the sharp step of height \(\log2\) is uniformly bounded even for fractional \(t\). Multiplication by the sup norm of \(v\) proves \eqref{step}. At \(t=j+1\) the partial sum is precisely \(B_j(v)\), and every other \(t\ge1\) selects a prefix too.
\end{proof}

Theorem~\ref{thm:gibbs} and Lemma~\ref{lem:step} show necessity for \(U_v\), without imposing any condition on how a competing gate acts in the height direction beyond its number bound. Taking \(v-w\) proves the necessity in Theorem~\ref{thm:main}.

\subsection{Two adjacent rows and a bounded stack of swaps}
Index an edge in the height ray by its lower endpoint \(j\). Let \(S_j\) exchange wires \((x,j)\) and \((x,j+1)\) at every site. Let \(D_j\) exchange \((x,j+1)\) and \((x+1,j)\) at every \(x\). The latter swaps use pairwise disjoint wires even at neighboring bonds. To make the \emph{spatial} gates disjoint within a layer, use the even bonds first and the odd bonds second. In the composite \(T_j=D_j S_j\), the lower digit follows the path
\[
 (x,j)\ \longmapsto\ (x,j+1)\ \longmapsto\ (x+1,j),
\]
and the upper digit follows the reverse displacement on its own row. Thus \(T_j=U_{e_j-e_{j+1}}\), where \(e_j\) denotes unit velocity on height \(j\). Opposite shifts from swaps and their telescoping as rows are stacked occur in the chiral swap drive \cite{po} and are described explicitly in \cite[Sec.~5.3, Fig.~11]{farrelly}. Here each physical site contains an infinite stack, with a different number weight on every row.

The same three layers implement \(T_j\) \emph{simultaneously} for any set of height edges with pairwise disjoint endpoints. In any one-site or two-site gate the indicated permutation of its wires sends finite subsets bijectively to finite subsets, and so defines a unitary on the whole Hilbert space. An occupied digit in such a gate goes up or down at most one height. Its outgoing weight is at most twice its incoming weight, in either time direction. Summing over the occupied digits proves \eqref{forms} with multipliers two and zero allowances on every basis vector, hence by diagonality as positive forms. This argument allows infinitely many height edges in a single physical gate. Reversing the layer order implements the inverse.

Suppose now \(|B_j(v)|\le M\) with \(M\) integral. For \(q=1,\ldots,M\), partition the edges with \(|B_j(v)|\ge q\) by the parity of \(j\) and by the sign of \(B_j(v)\). Edges in the same class share no endpoints. Execute the three-layer operation for that class, using \(T_j\) when the sign is positive and \(T_j^{-1}\) otherwise. There are at most \(4M\) classes over all rounds. The completed class operations are horizontal shifts on each row and commute, even when their elementary swaps would not. The signed multiplicity on edge \(j\) is \(B_j(v)\); thus the displacement on row \(k\) is \(B_k(v)-B_{k-1}(v)=v_k\), including at \(k=0\). The finite sequence of layers implements \(U_v\) on all finite-excitation wire configurations. By linearity, continuity and the faithful local representation it implements the full algebra automorphism, with no convergence of an infinite sequence of spatial layers needed. At \(M=0\) the circuit is empty. Applying the construction to \(v-w\) proves sufficiency.

For a single right-moving bottom digit, \(B_j=1\) for \emph{every} edge. Two parity classes use six layers. With only \(K\) digit rows these same layers restricted to the \(K-1\) edges instead give velocity list
\[
 (B_0,\ B_1-B_0,\ \ldots,\ B_{K-2}-B_{K-3},\ -B_{K-2})
 \quad(K\ge3).
\]
In particular the top row moves left. The finite-dimensional circuit never shifts the bottom row alone. The infinite-height gates are well defined independently of this control. Their truncations and inverses agree eventually on every fixed finite-excitation basis vector of a block and hence converge strongly there, not necessarily in operator norm. The missing boundary row is exactly what permits the single-row shift. Figure~\ref{fig:compiler} compares one pair of rows with the finite stack.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/wire-compiler.pdf}
\caption{\textbf{Compiling opposite displacements.} (A) The filled circle and open square track two digit wires initially at site zero. One on-site exchange and two diagonal bond layers return each to its initial height, one site to the right or left. The bond parity denotes its left endpoint. Gray dots are other wires, not vacant occupations. (B) Net row velocities for four heights with all three edge multiplicities equal to one: the two interior displacements cancel, and the top row compensates the moving bottom row. Both panels are wiring schematics.}\label{fig:compiler}
\end{figure}

\subsection{Circuit factors before or after transport}
\begin{proposition}\label{prop:orbit}
A harmonic digit transport normalizes the group of admissible circuits. For such a transport and an admissible circuit \(C\),
\[
 \chi_E(C U_v)=\chi_E(U_v)+\chi_E(C).
\]
In particular arbitrary circuit factors on either side preserve its information function modulo bounded functions of \(E\) at high energy.
\end{proposition}
\begin{proof}
Let \(G\) be supported on \(B\). In the vacuum representation the conjugate \(W=U_v G U_v^{-1}\) is supported on \(A=B^{+r}\). The nonnegative total number \(\mathsf N\) on this representation is preserved by the wire permutation, as is its form domain. Since \(G\) is the identity outside \(B\), \(G^*\mathsf N G\le\max(a,1)\mathsf N+b\). Conjugation gives the same bound for \(W\). Evaluating on vectors in \(\HH_A\) tensored with exterior vacuum gives \(W^*K_AW\le\max(a,1)K_A+b\). The inverse direction is identical. In a disjoint spatial layer, enlarged blocks have uniformly bounded overlap degree, hence admit a finite coloring into disjoint sublayers. The conjugated gates commute within the original layer, so this reordering does not change the automorphism. Repeating for \(U_v^{-1}\) proves normalization. In particular \(U_v=C_1U_w C_2\) implies \(U_vU_w^{-1}\) is a circuit, completing the two-sided assertion of Theorem~\ref{thm:main}.

For the entropy assertion remove the output half-circuits by Lemma~\ref{lem:collar}, retaining the gate \(V\) on its finite collar. Just after \(U_v\) all wires are in independent purified pairs with the reference partners determined by the shifts. Retain the complete pairs containing any output wire in the collar and all pairs crossing the cut. Their wires lie in a finite set of spatial sites on the doubled chain. Splitting the sites into their retained and omitted digit factors is legitimate by the finite-subset factorization. Before and after \(V\) this is a pure subsystem containing all of \(V\)'s inputs. The omitted factors are independent and contribute nothing to either cross mutual information. All retained entropies are finite. This holds initially by \eqref{harmonic}, and after \(V\) by its energy bound for the touched sites and subadditivity with the untouched factors. In the change of \(2\chi_E\), the entropy of each reference is fixed and the two complementary mixed entropies cancel by purity. Only the change of \(S(R)-S(L)\) on the retained outputs remains. Their system state before \(V\) is a product of the original thermal digit states. Thus the collar inputs are full independent thermal sites and uncorrelated with the untouched outputs. The two entropy changes are exactly those in \eqref{balance} for \(V\) alone. This proves the addition formula. Move any preceding circuits to the output by normalization and apply Theorem~\ref{thm:gibbs}.
\end{proof}
No step here asserts that an arbitrary QCA has a product thermal output.

\section{Classes beyond a single slope}\label{sec:classes}
Set \(\mathcal V=\ell^\infty(\N;\Z)\) and \(\mathcal B=\{v\in\mathcal V:\sup_j |B_j(v)|<\infty\}\). Theorem~\ref{thm:main} identifies the digit-transport group modulo arbitrary admissible circuits with \(\mathcal V/\mathcal B\). Equivalently the complete datum in this family is the cumulative displacement as a function of height modulo bounded error. There is a direct interpretation as \(H_0^{\mathrm{uf}}(\N;\Z)\), the degree-zero uniformly finite homology of the height ray with integer coefficients \cite{blank}. Its bounded zero-chains are precisely the sequences in \(\mathcal V\). Orient a nearest-neighbor edge toward its lower endpoint. Then a bounded integer one-chain with edge weights \(b_j\) has boundary \(b_k-b_{k-1}\) at vertex \(k\), where \(b_{-1}=0\). Conversely a bounded-propagation edge from \(i\) to \(j\) can be subdivided along the intervening nearest-neighbor edges without changing its boundary. With maximum length \(r'\), only \(O((1+r')^2)\) such ordered edges use any fixed nearest-neighbor edge, preserving bounded coefficients. The resulting boundaries are exactly \(\mathcal B\). The ray in this computation indexes internal number scales. Other connections between QCA and coarse homology concern spatial algebra nets \cite{ji,ludewig}. The necessity proof above never assumes a height propagation bound on an admissible gate.

\begin{corollary}\label{cor:real}
The assignment \(\alpha\mapsto[U_{v^{(\alpha)}}]\) with
\[
 v_k^{(\alpha)}=\lfloor(k+1)\alpha\rfloor-\lfloor k\alpha\rfloor
 \quad(\alpha\in\R)
\]
is an injective additive homomorphism into \(\mathcal V/\mathcal B\) under the identification above. Its representative has \(\chi_E=\alpha s(E)+O_\alpha(1)\).
\end{corollary}
\begin{proof}
The velocities are bounded integers and telescope to \(B_j=\lfloor(j+1)\alpha\rfloor\). Distinct slopes differ by an unbounded amount in their partial sums. The partial sum for \(v^{(\alpha)}+v^{(\eta)}-v^{(\alpha+\eta)}\) is always \(-1\) or zero, so its relative transport is a circuit by Theorem~\ref{thm:main}. Equation~\eqref{step} gives \(\chi_\beta=\alpha\log(1/\beta)+O_\alpha(1)\), and \(s(E)=\log(1/\beta)+O(1)\) near \(\beta=0\).
\end{proof}

If \(v_k=1\) just at the positive square heights, \(B_j=\lfloor\sqrt j\rfloor\). At \(t=\log_2(1/\beta)\), \eqref{step} gives \(\chi_\beta=(\log2)\sqrt t+O(1)\): the normalized slope vanishes but no circuit implements the operation. More generally the bounded differences \(\lfloor(k+1)^p\rfloor-\lfloor k^p\rfloor\) for \(0<p<1\) give growth of order \(t^p\). A limit of the normalized flow need not exist. For example take consecutive blocks of alternating zeros and ones on the half-open height intervals \([n_{j-1},n_j)\), where \(n_j=2^{2^j}\) (choose the initial segment arbitrarily). Among the first \(n_j\) entries, at most \(n_{j-1}\) differ from the last block, a fraction at most \(n_{j-1}/n_j\), tending to zero. Thus the two subsequences of endpoint slopes approach zero and one. By contrast, a single positive and a single negative unit velocity cancel modulo circuits regardless of the separation of their heights: the primitive on the intervening height edges has magnitude at most one.

Figure~\ref{fig:flows} contrasts the irrational and square-height examples. Normalizing the former exposes its nonzero slope; leaving the latter unnormalized exposes growth that a slope alone misses.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/flow-profiles.pdf}
\caption{\textbf{Two distinct thermal-flow profiles.} Symbols evaluate \eqref{thermalflow} for the harmonic probe at the eight displayed sampling scales (each doubling of \(t\) from 8 to 1024); the horizontal axes are logarithmic. (A) For the floor-difference sequence with \(\alpha=1/\sqrt2\), the normalized flow approaches the dashed level \(\alpha\). (B) For positive square heights only, the unnormalized flow has leading term \((\log2)\sqrt t\) (dashed). The analytic references are not fitted to the symbols.}\label{fig:flows}
\end{figure}

\paragraph{Fixed-energy approximation.}
Set \(v^{[K]}_k=v_k\) for \(k\ge K\) and zero otherwise. Its difference from \(v\) has finite support, so the circuit class is unchanged. For the output on a finite interval \(A\), only the input on \(A^{+r}\) matters. Project that input onto configurations with no digit at height \(K\) or higher. If its mean number is at most \(F\), the excluded weight is at most \(F/2^K\). On the good subspace all high digits feeding \(A\) are vacuum and low digits stay put, so the two reduced channels agree, even with a reference. A purification and its normalized good projection differ by at most \(2\sqrt{F/2^K}\) in trace norm when the projection has positive probability. Contractivity and the triangle inequality bound the channel difference by \(\min(2,4\sqrt{F/2^K})\); the trivial bound covers zero good probability. Thus representatives of every digit class approach identity locally at each fixed energy. If instead \(\sum_{x\in A^{+r}}N_x^p\) has mean at most \(F\), the same argument replaces \(2^K\) by \(2^{pK}\). Such approximation \cite{arzani} is distinct from exact circuit equivalence.

\section{How the spectrum changes the answer}\label{sec:spectra}
The capacity bound \eqref{capacity} uses the Gibbs state for the actual reference \(H\). In the first result below it is more useful to keep the \emph{probe} fixed while changing the \emph{resource}. In the spin comparisons that follow, the probe instead varies with the reference.

\subsection{Positive powers of number}
\begin{theorem}\label{thm:powers}
For every fixed \(p>0\), the criterion \eqref{criterion} for implementing the relative digit transport \(U_vU_w^{-1}\) by a circuit still holds with resource \(K_B=\sum_{x\in B}N_x^p\).
\end{theorem}
\begin{proof}
Use the harmonic Gibbs probe \eqref{harmonic}, not the Gibbs state of \(N^p\). Its random occupation \(n\) has tail \(\Pr(n>u)=e^{-\beta(\lfloor u\rfloor+1)}\le e^{-\beta u}\); thus integrating \(p u^{p-1}\Pr(n>u)\) gives \(\mathbb E[n^p]\le\Gamma(1+p)\beta^{-p}=O_p(E^p)\) for \(E\ge1\). Reduction to a collar as before gives total \(N^p\) output energy \(O(E^p)\). Integral comparison with \(\int_0^\infty e^{-\lambda x^p}\,dx\) gives
\[
 Z_p(\lambda)=\sum_{n\ge0}e^{-\lambda n^p}
       \le 1+\Gamma(1+1/p)\lambda^{-1/p}.
\]
Gibbs comparison at \(\lambda=E^{-p}\) bounds either collar marginal entropy by \(m_j\log E+O(1)\). The joint entropy is \(ms(E)\), unchanged by the cut gate. Subadditivity using the upper bound on the opposite marginal gives the matching \(m_j\log E-O(1)\) lower bound. Equation~\eqref{balance}, which only uses the purity of the chosen probe, gives \(\chi_E=O(1)\). Equations~\eqref{thermalflow}--\eqref{step} for the very same probe give necessity.

For sufficiency, each gate in the construction acts on \(s\le2\) sites and changes their occupation vector \(n\) to \(n'\) with \(\sum n_i'\le2\sum n_i\). For \(p\ge1\) use convexity and for \(0<p<1\) use concavity to obtain
\[
 \sum_i (n'_i)^p\le s^{\max(1-p,0)}\Big(\sum_i n'_i\Big)^p
       \le 2^p s^{|p-1|}\sum_i n_i^p .
\]
The same estimate holds for the inverse and extends from the number basis to forms. This proves the relative-transport criterion, not equality of the full gate groups. It does not require the exact number conservation used in Proposition~\ref{prop:orbit}.
\end{proof}

\subsection{A finite spin with harmonic or sparse ancillary levels}
Tensor a \(d\)-level spin (\(d\ge2\)) with each oscillator, and first assign zero energy to the spin. The energy is the oscillator reference tensored with the spin identity. Embedding a spin QCA means it acts exactly as identity on the oscillators; no initialization or postselection of them is permitted.
\begin{theorem}\label{thm:spin}
For harmonic reference \(N\), an embedded finite-dimensional spin shift can be implemented by an admissible circuit. In fact every embedded one-dimensional QCA on a homogeneous finite-dimensional spin chain is a circuit after this stabilization. For reference \(e^N-1\), the relative operation of two such embedded QCA is an admissible circuit if and only if their finite-dimensional GNVW indices agree. Both conclusions are unchanged by adding a bounded one-site spin energy.
\end{theorem}
\begin{proof}
For a shift of a \(d\)-dimensional spin write the oscillator in base \(d\), with digits \(0,\ldots,d-1\) at energies \(1,d,d^2,\ldots\) per digit unit. Insert the spin as an extra bottom row of the same dimension and zero weight. The constant-edge construction with two height parities shifts exactly that bottom row in six layers, leaving \emph{every oscillator row} in its original place at the end. Swaps between positive-weight neighbors change a weight by a factor at most \(d\). A formerly zero-weight digit can add at most \(d-1\) per site to the first oscillator row. Consequently a gate on \(s\le2\) sites has energy multiplier \(d\) and allowance \(s(d-1)\), and likewise for its inverse. Translating just a spin tensor factor of dimension \(q\) uses the base-\(q\) oscillator and leaves the rest of the spin alone.

To see why this covers every finite spin index, let the one-site spin dimension be \(d\). The finite-dimensional index theorem \cite[Theorem~9]{gnvw} gives a positive rational index with prime factors among those of \(d\): after blocking to nearest-neighbor range its numerator and denominator divide powers of \(d\) by the support-algebra dimension identities. Each prime dividing \(d\) is the index of the right shift of a tensor factor of that dimension, in the sign convention of \eqref{chi}. Compose powers of these shifts or their inverses to realize the given rational index. The relative spin automorphism of index one is a spin circuit by the same theorem. Its gates act trivially on the harmonic resource, and each of the factor shifts has the oscillator circuit just constructed. This argument uses the finite-dimensional classification, not a classification of general stabilized automata.

For the sparse reference set \(u=\log(1/\beta)\), \(y_n=e^{n-u}\), and \(Z_0=\sum_{n\ge0}e^{-y_n}\), so \(Z_\beta=e^\beta Z_0\) for the oscillator. Terms up to \(\lfloor u\rfloor\) have total deficit from one bounded by \(\sum_{n\le u}y_n=O(1)\), and the tail above \(u\) sums to \(O(1)\) by superexponential decay. Thus \(Z_0=u+O(1)\). Likewise \(\sum_n y_n e^{-y_n}=O(1)\): use \(y_n\) below the threshold and the summable majorant \(e^\ell\exp(-e^\ell)\) at \(n=\lceil u\rceil+\ell\) above it. The term at \(n=\lfloor u\rfloor\) alone bounds the sum away from zero for large \(u\). It follows that for the oscillator
\begin{align}
 \beta E_\beta&=\frac{\sum_n y_ne^{-y_n}}{Z_0}-\beta=\Theta(1/u),\label{sparse}\\
 s_\beta&=\log Z_0+\frac{\sum_n y_ne^{-y_n}}{Z_0}
              =\log u+O(1/u).\notag
\end{align}
The order bounds do not require the coefficient in \(u\beta E_\beta\) to have a limit. The zero-energy spin adds \(\log d\) to \(s_\beta\) and nothing to \(E_\beta\), so \eqref{capacity} forces the circuit contribution to vanish at high temperature.

For an embedded spin QCA the stationary oscillator pairs make no cross contribution. The maximally entangled spin input gives exactly the signed logarithmic index in \eqref{chi} by the chiral information formula \cite[Proposition~4.7]{rww} (see also \cite{ddp}), normalized here to \(+\log d\) for a right shift. Apply this to the relative operation of two embedded QCA. If the indices differ, its nonzero constant value is impossible for a circuit. Equal indices give a spin circuit by \cite{gnvw}, which leaves the oscillator energy unchanged. This implication needs no spectral sparseness. The converse used only the vanishing of \(\beta E_\beta\), a sufficient condition when the Gibbs probe exists with finite mean energy near zero inverse temperature. We do not claim necessity.

Finally adding a bounded one-site spin Hamiltonian changes the finite-block reference by a bounded operator. The inequalities \eqref{forms} are equivalent after adjusting their additive constants (and a scalar shift may be used to keep the energy nonnegative). The circuit classes are therefore unchanged. This last step does not identify a finite-temperature, nonmaximally entangled spin probe with the logarithmic index.
\end{proof}

Figure~\ref{fig:sparse} illustrates the sparse oscillator estimates. Its horizontal variable is the natural logarithm of inverse temperature, distinct from the base-two variable of Figure~\ref{fig:flows}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/sparse-spectrum.pdf}
\caption{\textbf{The sparse reference \(H=e^N-1\), without the spin.} Symbols are finite Gibbs sums at each doubling of \(u\) from 8 to 1024. (A) \(\beta E_\beta\) against the scale \(1/u\), on logarithmic axes. The theorem gives order \(1/u\), not a fitted or universal unit coefficient. (B) The entropy correction after subtracting \(\log u\) and multiplying by \(u\), with a linear, expanded vertical scale. The markers illustrate bounded size at the sampled temperatures; integer samples do not resolve possible dependence on the fractional part of \(u\).}\label{fig:sparse}
\end{figure}

For a finite number of additional stationary \emph{harmonic} oscillators per site the obstruction for \(U_v\) on the original oscillator persists: the collar argument counts all oscillator modes, and the stationary pairs contribute zero to \eqref{chi}. Thus absorbing a finite spin is different from absorbing a whole oscillator.

\subsection{Logarithmic energy and the full shift}
\begin{proposition}\label{prop:log}
For \(H=\log(1+N)\) on each site, the full right translation of the oscillator chain is an admissible circuit with two layers of three-site gates, each with energy multiplier two in both directions.
\end{proposition}
\begin{proof}
Use the pack-and-unpack construction of Jones, Sopenko and Thorngren \cite[Remark~4.18]{jst}, realized by the bijection
\[
 \pi(a,b)=\frac{(a+b)(a+b+1)}2+b\qquad (a,b\in\N).
\]
Indeed the values on \(a+b=s\) fill the consecutive integers from \(s(s+1)/2\) to \((s+1)(s+2)/2-1\). With \(h(n)=\log(1+n)\), the bounds
\[
 1+\pi(a,b)\le (1+a+b)^2\le(1+a)^2(1+b)^2,
 \qquad \max(a,b)\le\pi(a,b)
\]
give \(h(\pi(a,b))\le2[h(a)+h(b)]\) and \(h(a)+h(b)\le2h(\pi(a,b))\). The three-site permutation
\[
 (n_1,n_2,n_3)\longmapsto(a,b,\pi(n_2,n_3)),
 \qquad(a,b)=\pi^{-1}(n_1),
\]
therefore costs at most twice the incoming logarithmic energy, in either direction, as a form bound. Apply it on triples starting at \(3i\) and then on triples starting at \(3i+2\). Write the initial triple as \((u_i,v_i,w_i)\). The second layer at \(3i+2\) unpacks \(\pi(v_i,w_i)\) and packs the two pieces of \(u_{i+1}\), so its three outputs there are \((v_i,w_i,u_{i+1})\). This is exactly the right shift. The identity of the basis permutations gives the same identity on coherent inputs and on full local algebras.
\end{proof}

The harmonic cost of that particular intermediate packing is visible without any asymptotic estimate. If \(A,B\) are independent geometric occupations of mean \(E\), then \(\mathbb E A^2=2E^2+E\). Expanding the pairing polynomial yields \(\mathbb E\pi(A,B)=3E^2+3E\). A three-site input with its first site in vacuum and the other two thermal thus has mean number \(2E\) and output mean \(3E^2+3E\). No fixed affine number bound is possible for that gate. In fact set the first and third inputs to vacuum and give the second occupation a distribution proportional to \((n+1)^{-3}\). It has finite first moment and infinite second moment, so the packed output \(\pi(n,0)=n(n+1)/2\) has infinite mean number. Theorem~\ref{thm:gibbs} excludes \emph{all} alternatives for the full harmonic shift. Conversely the logarithmic reference has \(Z_\beta=\sum_{n\ge0}(1+n)^{-\beta}=\zeta(\beta)\), finite only for \(\beta>1\). There is no high-temperature limit of normal Gibbs probes for this spectrum, and hence no conflict with \eqref{capacity}. The examples compare resources on the same separable space; they do not assert a dichotomy for all spectra.

\section{A finite-ring bound for correlated outputs}\label{sec:ring}
For the harmonic probe, a digit transport preserves the product Gibbs state of the system. This uses independence of its binary digits, not just invariance of the one-site mean energy. General local dynamics need not preserve that product. On finite rings there is still an entropy estimate for the system marginals. It uses the Gibbs free-energy comparison underlying thermal mutual-information bounds \cite{wolf}; finite-dimensional QCA and information area laws are treated in \cite{piroli}.

\begin{proposition}\label{prop:ring}
On each of a family of finite oscillator rings let \(U\) be a unitary of range at most \(r\) in both directions. Assume \(UN_xU^*\) and \(U^*N_xU\) are localized on the \(r\)-neighborhood \(B_r(x)\) and bounded above there, as forms, by \(a\sum_{y\in B_r(x)}N_y+b\) with common constants independent of ring size and position. Put \(\rho=U\gamma_\beta^{\otimes n}U^*\) for a ring of size \(n\), with the harmonic Gibbs probe of mean \(E\). For each fixed finite interval \(A\) in the ring,
\begin{equation}\label{ring}
 \bigl|S(\rho_A)-|A|s(E)\bigr| + I(A:A^c)_\rho
          \le C_{|A|,r,a,b}\,\beta(E+1).
\end{equation}
For a fixed further admissible finite-block gate \(G\), the change of the entropy of either side of a ring bipartition is \(O(1)\) uniformly in ring size at high temperature.
\end{proposition}
\begin{proof}
Write \(K=\sum_xN_x\), \(K'=UKU^*=\sum_x h'_x\). The summands \(h'_x=UN_xU^*\) are positive and have the stated range and form bounds. For each output site, \(\Tr(\rho N_x)=\Tr(\gamma_\beta^{\otimes n}U^*N_xU)\le a(2r+1)E+b\). This gives finite entropies on each finite ring by \eqref{gibbsvar}. Replace just \(A\) by independent input Gibbs sites, setting \(\sigma=\gamma_\beta^{\otimes |A|}\otimes\rho_{A^c}\). Since \(\rho\) is Gibbs for \(K'\), positivity of \(D(\sigma\Vert\rho)\) gives
\begin{align}
 |A|s(E)-S(\rho_A)+I(A:A^c)_\rho
    &= S(\sigma)-S(\rho) \notag\\
    &\le \beta\Tr K'(\sigma-\rho)
      \le C\,\beta(E+1).\label{reset}
\end{align}
To see the last inequality, terms supported away from \(A\) cancel exactly, since \(\sigma\) and \(\rho\) agree on their supports. Applying this equality to the bounded positive spectral truncations of \(h'_x\) and taking the increasing limit gives \(\Tr(\sigma h'_x)=\Tr(\rho h'_x)=E<\infty\) for each such term. The number of remaining terms depends only on \(r,|A|\). For each use \(\Tr(\rho h'_x)\ge0\); in \(\sigma\) all ordinary local number means are at most \(\max(E,a(2r+1)E+b)\), and the form bound therefore bounds \(\Tr(\sigma h'_x)\). No factor of the ring size occurs.

For the opposite entropy bound, \eqref{gibbsvar} on \(A\) gives \(S(\rho_A)-|A|s(E)\le C'\beta(E+1)\) using the same local energy estimate. Together with \eqref{reset} and \(I\ge0\) this gives \eqref{ring}, up to an increase in the constant. The argument also applies to a subset of a fixed bounded interval, since only the number of local terms meeting it matters.

For the last assertion, split one side into the touched sites \(D\) and its untouched remainder \(X\). The marginal of \(X\) does not change, so
\[
 \Delta S(DX)=\Delta S(D)-\Delta I(D:X).
\]
Both before and after the gate, \eqref{ring} bounds the absolute entropy deviation on \(D\) and \(I(D:X)\le I(D:D^c)\). To check the hypotheses for \(GU\), write \(B\) for the gate block. In \(U^*(G^*N_xG)U\), the inner conjugation leaves \(N_x\) unchanged outside \(B\); inside \(B\) use \(N_x\le K_B\) and \eqref{forms}, then apply the \(U^*N_yU\) bounds term by term. In \(G(UN_xU^*)G^*\), first bound the inner operator by the neighborhood sum. Terms outside \(B\) are unchanged by \(G\); those in \(B\) sum to at most \(K_B\) before conjugation, so use the bound on \(GK_BG^*\). Both estimates have enlarged range and constants depending on the fixed gate, not the ring size. Finally \(\beta(E+1)\) is bounded as \(\beta\downarrow0\). The same reasoning applies to the other side.
\end{proof}
This proposition neither furnishes finite-ring realizations of a given infinite-line QCA nor separates the two boundaries of a ring bipartition into individual reference-information flows. Even a two-site swap can leave the unpurified Gibbs state unchanged while each cross-reference mutual information increases by \(2s(E)\). A system-relative-entropy estimate alone cannot establish their directed cancellation for arbitrary correlated outputs.

\section*{Finite checks and scope}
The finite-height compiler can be tested without an occupation cutoff in the wire labels. Give every digit on a ring a distinct label, apply the swaps, and compare each final row to a cyclic shift of the initial row. In 160 tests on even rings with 3 to 64 heights and signed integer edge weights of magnitude at most five, the permutations agreed in every case, including the compensating top velocity. At 4, 8, 16, 32 and 64 heights the unit-edge example gave a six-layer bottom/right and top/left shift, with the interior rows fixed.

The numerical symbols in Figure~\ref{fig:flows} sum digit heights \(0\le k<t+16\) in \eqref{thermalflow}. Those in Figure~\ref{fig:sparse} sum weights \(e^{-y_n}\) and energy weights \(y_n e^{-y_n}\) at \(y_n=e^{n-u}\), \(0\le n<u+12\). The omitted tails decay superexponentially. Equal numerical values of \(t\) and \(u\) in the two figures correspond to different inverse temperatures. These finite checks illustrate the bounds; they do not yield them.

\paragraph{Scope.}
The complete criterion here is for spatially uniform bounded digit displacements and their circuit orbits. The sufficiency construction permits infinitely many disjoint height swaps in a local spatial gate. Changing the model to gates of bounded digit complexity or given laboratory generators would require another argument. The depth upper bound need not be optimal. We have not proved additivity, cut independence, or completeness of any diagnostic for arbitrary nonlinear oscillator QCA. Fixed-energy approximation loses some of the distinctions measured here. Nor do these exact circuit obstructions exclude general finite-time dynamics of unbounded Hamiltonians: that inference would require quantitative locality and continuity estimates uniform enough in energy, beyond finite-dimensional index results \cite{rww}.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis and critique. Astra 6.2 Ultra assisted with manuscript preparation. Gemini Neon High reviewed a draft. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}\small\raggedright\setlength{\itemsep}{2pt}
\bibitem{gnvw} D. Gross, V. Nesme, H. Vogts and R.~F. Werner,
Index theory of one dimensional quantum walks and cellular automata,
\emph{Commun. Math. Phys.} \textbf{310} (2012), 419--454. \arx{0910.3675}.
\bibitem{ddp} B.~R. Duschatko, P.~T. Dumitrescu and A.~C. Potter,
Tracking the quantized information transfer at the edge of a chiral Floquet phase,
\emph{Phys. Rev. B} \textbf{98} (2018), 054309. \arx{1804.02004}.
\bibitem{rww} D. Ranard, M. Walter and F. Witteveen,
A converse to Lieb--Robinson bounds in one dimension using index theory,
\emph{Ann. Henri Poincar\'e} \textbf{23} (2022), 3905--3979. \arx{2012.00741}.
\bibitem{jst} C. Jones, N. Sopenko and R. Thorngren,
Quantum cellular automata and invertible phases of matter (2026). \arx{2608.26456}.
\bibitem{vl} L. van Luijk, Energy-limited quantum dynamics,
\emph{Commun. Math. Phys.} \textbf{406} (2025), 120. \arx{2405.10259}.
\bibitem{gong} Z. Gong and T. Guaita, Topology of quantum Gaussian states and operations (2021). \arx{2106.05044}.
\bibitem{fusion} C. Jones and J. Lim, An index for quantum cellular automata on fusion spin chains (2023). \arx{2309.10961}.
\bibitem{po} H.~C. Po, L. Fidkowski, T. Morimoto, A.~C. Potter and A. Vishwanath, Chiral Floquet phases of many-body localized bosons, \emph{Phys. Rev. X} \textbf{6} (2016), 041070. \arx{1609.00006}.
\bibitem{farrelly} T. Farrelly, A review of quantum cellular automata, \emph{Quantum} \textbf{4} (2020), 368. \arx{1904.13318}.
\bibitem{blank} M. Blank and F. Diana, Uniformly finite homology and amenable groups,
\emph{Algebr. Geom. Topol.} \textbf{15} (2015), 467--492. \arx{1309.6097}.
\bibitem{ji} M. Ji and B. Yang, Quantum cellular automata: the group, the space, and the spectrum (2026). \arx{2602.16572}.
\bibitem{ludewig} M. Ludewig, Quantum cellular automata are a coarse homology theory (2026). \arx{2603.10501}.
\bibitem{arzani} F. Arzani, R.~I. Booth and U. Chabaud, Can effective descriptions of bosonic systems be considered complete? (2025). \arx{2501.13857}.
\bibitem{wolf} M.~M. Wolf, F. Verstraete, M.~B. Hastings and J.~I. Cirac, Area laws in quantum systems: mutual information and correlations, \emph{Phys. Rev. Lett.} \textbf{100} (2008), 070502. \arx{0704.3906}.
\bibitem{piroli} L. Piroli and J.~I. Cirac, Quantum cellular automata, tensor networks, and area laws, \emph{Phys. Rev. Lett.} \textbf{125} (2020), 190402. \arx{2007.15371}.
\end{thebibliography}
\end{document}